\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bellman's lost-in-a-forest problem for parallelograms},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\e}{\mathbf e}

\title{Bellman's lost-in-a-forest problem for parallelograms}
\author{Vamshi Jandhyala}
\date{Preprint, 2 January 2027; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Bellman asked for the shortest path that is certain to lead out of a forest of known shape when the starting point
and direction are unknown. For a convex forest this is the shortest curve that fits in the interior under no rigid
motion, the escape length. We study parallelograms, with or without reflections allowed as motions. First, for every
parallelogram and either convention the escape length is attained and is given by a finite prescription: real
arithmetic, comparisons and real roots of polynomials in the cosine and sine of the angle and the width ratio,
followed by a minimum of finitely many expressions with inverse tangents. The same prescription returns a shortest
path, and some shortest path has a number of arcs and links bounded in terms of the parallelogram alone. Second, we
give closed forms in three regimes. For acute angle at least $60^\circ$ the answer is the least of the diameter, a
two-link length and Zalgaller's strip constant, and the two conventions differ on an explicit set. On a region of
angles from $15^\circ$ to $30^\circ$ next to the rhombi the answer is two sides of an equilateral triangle in both
conventions, and it stays so after either acute corner, or both, is cut off to an explicit depth. On a neighbouring
region the conventions separate: for acute angles below $30^\circ$ and past an explicit threshold the direct answer is a two-link path strictly shorter
than the V, no mirror image of which is optimal, while the reflected answer stays the V. Finally, no equilateral V is
optimal for any parallelogram with acute angle above $30^\circ$. Parts of the lower bounds are certified in interval
arithmetic.
\end{abstract}

\section{Introduction}

Bellman~\cite{Bellman} asked in 1956 for the shortest path guaranteed to lead out of a forest whose shape and size
are known when the starting point and direction are not. For a convex forest $K$ the answer is the escape length
$E(K)$, the infimum of the lengths of curves that fit in the interior of $K$ under no rigid motion. One may allow
direct motions only, or reflections as well; the second convention gives a value at least as large. Finch and
Wetzel~\cite{FW} surveyed the problem in 2004. A compact convex set is \emph{fat} if it contains a $60^\circ$
rhombus whose long diagonal is a diameter of the set; they proved that the escape length of a fat forest is its
diameter (their Theorem~4), using the result of Poole and Gerriets~\cite{PG} on covers for arcs. The same survey
settles every rectangle, from two ingredients: the strip of Zalgaller~\cite{Zalgaller}, since a curve shorter than the
strip constant $Z=2.27829\ldots$ fits in an open strip of width one (Schaer~\cite{Schaer} proved that the strip path
is unique), and the criterion of Jones and Schaer~\cite{JS} for a rectangle to contain a congruent copy of every curve
of a given length. Gerriets and Poole~\cite{GP74} cut an obtuse corner off the $60^\circ$ rhombus and kept a cover for
arcs of constant length; Theorem~\ref{thm:clip} below cuts acute corners, and its conclusion is about escape, not
covers.

Among other parallelograms, Amano solved the $30^\circ$ rhombus~\cite{Amano} and every rhombus was solved
in~\cite{PaperB}. Deng computed numerical escape paths for $72$ parallelograms with unequal sides~\cite{Deng2},
without lower bounds. Canel~\cite{Canel} studied computability. For a general forest the escape length can be computed after an
arbitrarily small perturbation; for a convex forest his remark after Theorem~4.3 shows that the two one-sided
approximations agree, so the escape length is computable relative to the signed distance function of the forest, and a shortest
path can be computed in the limit, with no perturbation. That argument gives no exact values, no description of the shortest paths and no bound on their
complexity. Gibbs~\cite{Gibbs} argued that for convex polygons with no two sides parallel a shortest escape path is
made of straight links and circular arcs, under the assumption that the arcs have constant curvature; parallelograms
are outside that class. As far as we found in a literature search dated
2 January 2027 (arXiv newest first, works citing~\cite{FW}, \cite{Deng2} and~\cite{Canel}, MathOverflow, Mathematics
Stack Exchange, Zenodo and the public repositories of formal proofs), no exact escape length was known for a
parallelogram with unequal sides outside the fat range, the rectangles and the strip range described after
Theorem~\ref{thm:finite}.

This paper treats every parallelogram. Theorem~\ref{thm:finite} gives an exact finite prescription for the escape
length and a shortest path, in both conventions, and Theorem~\ref{thm:optimizers} describes all shortest paths. These
are structural results: the prescription is far too large to run in general. Theorems~\ref{thm:large}--\ref{thm:chiral}
and~\ref{thm:clip} are explicit. Figure~\ref{fig:shapes} shows a parallelogram of the V band and its clipped forests.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_shapes.pdf}
\caption{Left: the parallelogram with $a=20^\circ$, $q=3.75^\circ$ ($r=1.0488777605$), in width units, and a
placement of the equilateral V of length $T=2.1850485279$ that touches all four sides. Middle and right: the forests
obtained by cutting one or both acute corners at the least depth allowed by Theorem~\ref{thm:clip},
$D=0.4130321690$. Every convex forest between a shaded region and the dashed parallelogram has escape length $T$.}
\label{fig:shapes}
\end{figure}

\section{Setting and results}\label{sec:results}

Fix unit normals $n_1=(1,0)$ and $n_2=(\cos a,\sin a)$ with $0<a\le90^\circ$, and write $X=p\cdot n_1$, $Y=p\cdot n_2$.
Put
\[
 P=P(a,r)=\{\,|X|\le\tfrac12,\ |Y|\le\tfrac r2\,\},\qquad r\ge1,
\]
the intersection of two strips of widths $1$ and $r$ whose normals make the angle $a$. Its acute angle is $a$ and its
sides are $1/\sin a$ and $r/\sin a$. Every parallelogram is similar to exactly one $P(a,r)$, and escape lengths scale
with the forest. Write $E_+(P)$ for the escape length under direct motions and $E_\pm(P)$ under all rigid motions, so
$E_+\le E_\pm$; we write $E$ when the two agree. Angles in statements are in degrees; in Sections~\ref{sec:sorted}
to~\ref{sec:optimizers} they are in radians. We write $\e(\theta)=(\cos\theta,\sin\theta)$ and
$\e'(\theta)=\e(\theta+90^\circ)$.

\subsection{Every parallelogram}

\begin{theorem}\label{thm:finite}
For every $0<a\le90^\circ$, $r\ge1$ and either convention, the escape length of $P(a,r)$ is attained. There is a
finite prescription whose operations on the input $(\cos a,\sin a,r)$ are real arithmetic, comparisons and real roots
of polynomials, ending with the least of finitely many expressions
\[
 -c_0+\sum_j\bigl(\alpha_j\sin t_j-\beta_j\cos t_j\bigr)+\sum_j2c_j\bigl(\arctan z_j-\arctan z_j'\bigr),
\]
with $c_0,c_j,\alpha_j,\beta_j,z_j,z_j'$ and $\tan(t_j/2)$ algebraic over $\mathbb Q(\cos a,\sin a,r)$; it
returns the escape length, and an expression attaining the least value, whose data give a shortest path. Some shortest path is a finite chain of straight links and circular arcs whose number is bounded by an
explicit function of $(a,r)$.
\end{theorem}

The bound depends on $(a,r)$ through the first return of multiples of $2a$ to a fine mesh modulo $180^\circ$ and
through $r-1$; it does not depend on the competitor. The last step, a minimum and an argmin over finitely many
expressions with inverse tangents, compares real numbers outside the algebraic arithmetic of the earlier steps; we do
not claim a symbolic test of equality between two such expressions. For $r\ge Z$ the answer is $Z$ in both
conventions, since a curve shorter than $Z$ fits in the open strip of width one and then has every projection shorter
than $Z\le r$; this is the strip range. (The prescription branches on the algebraic test $r\ge3$; for $Z\le r<3$ its
general branch returns the same value.)

\begin{theorem}\label{thm:optimizers}
For every parallelogram and either convention, align the displacement of a shortest path horizontally. Then every
velocity angle lies in $[-90^\circ,90^\circ]$, and the path traverses its velocities either in decreasing angle (the
sorted order) or in its reverse, up to rigid motion and parametrisation, with one exception: there is no horizontal
velocity, the velocities of one sign of angle form a single straight link, and the others form a fan that is split
into two parts, traversed in order of decreasing and then increasing absolute angle, before and after the link. The
admissible splits are exactly those passing a semialgebraic test in the displacement of the first part, stated in
Section~\ref{sec:optimizers}.
\end{theorem}

\subsection{Explicit answers}

For $60^\circ\le a\le90^\circ$ put $c=\cos a$, $s=\sin a$ and
\[
 D=\sqrt{1+\Bigl(\frac{r+c}s\Bigr)^2},\qquad
 B=\begin{cases}D,&Dc\le1,\\ r+2c,&Dc>1.\end{cases}
\]
$D$ is the diameter of $P$.

\begin{theorem}[computer-assisted]\label{thm:large}
For $60^\circ\le a\le90^\circ$ and every $r\ge1$,
\[
 E_+(P)=\min(B,Z),\qquad E_\pm(P)=\min(D,Z).
\]
The two conventions differ exactly when $Dc>1$ and $r+2c<Z$. When $Dc>1$, $a>60^\circ$ and $r+2c\le Z$, a direct
shortest path is the link of length $1/c$ at angle $180^\circ-2a$ followed by the horizontal link of length
$r+2c-1/c$.
\end{theorem}

The full list of shortest paths is in Section~\ref{sec:large}. Theorem~\ref{thm:large} agrees with all $27$ of
Deng's numerical cases with acute angle at least $60^\circ$ to within $1.3\times10^{-6}$~\cite{Deng2}; Deng allows
rotations only, so the comparison is with $E_+$.

For $0<a<90^\circ$ and a parameter $q$ put
\[
 l=30^\circ-\tfrac a2+q,\qquad L=30^\circ-\tfrac a2-q,\qquad r=\frac{\cos L}{\cos l},\qquad T=2\sec l .
\]
For fixed $a\le30^\circ$, $r$ increases from $1$ with $q$. An \emph{equilateral V} is a path along two sides of an
equilateral triangle.

\begin{theorem}\label{thm:noV}
For $30^\circ<a\le90^\circ$ and every $r\ge1$, no equilateral V is a shortest path of $P(a,r)$ under either
convention.
\end{theorem}

Let $\mathcal R$ be the union of the closed boxes
\[
 [15,18]\times[0,2],\qquad [18,30]\times[0,2.5],\qquad [19,25]\times[2.5,3.75]
\]
in the $(a,q)$ plane. On $\mathcal R$ the width ratio $r$ runs from $1$ to $1.0502426237$ (at $a=19^\circ$,
$q=3.75^\circ$).

\begin{theorem}[computer-assisted]\label{thm:V}
For $(a,q)\in\mathcal R$, with or without reflections,
\[
 E(P)=2\sec l=\frac{2\sqrt{1+r^2-2r\cos(60^\circ-a)}}{\sin(60^\circ-a)} .
\]
The shortest paths are exactly the equilateral V's of side $\sec l$, up to rigid motion, reversal and
parametrisation.
\end{theorem}

The two expressions agree because $\cos L=\cos(60^\circ-a-l)$ gives $r=\cos(60^\circ-a)+\sin(60^\circ-a)\tan l$.
At $q=0$ the parallelogram is a rhombus and the value is the V of~\cite[Section~4.2]{PaperB}. For $q>0$ the
parallelograms are not fat: their minimum width is $1$ while their long diagonal exceeds the side $r/\sin a\ge2$, and a
$60^\circ$ rhombus with long diagonal $d$ has width $d/2$.

Let $\mathcal S$ be the union of
\[
 [26,27]\times[0,5.5],\qquad [27,29]\times[0,6],\qquad [29,30]\times[0,6.5].
\]
For $a\le30^\circ$ put
\[
 q_*=\arctan\Bigl(\tan\bigl(30^\circ-\tfrac a2\bigr)\,\frac{\sin60^\circ-\sin a}{\sin60^\circ+\sin a}\Bigr),
\]
and for a parameter $t$
\[
 f=120^\circ-a+t,\quad g=60^\circ-a-t,\quad x=\frac{1/r-\cos g}{\sin g},\quad
 y=\frac{1/r-\cos a+x\sin a-\cos f}{\sin f},
\]
\[
 F(t)=r\bigl(\sqrt{1+x^2}+\sqrt{1+y^2}\bigr).
\]

\begin{theorem}[computer-assisted]\label{thm:chiral}
Let $(a,q)\in\mathcal S$.
\begin{enumerate}
\item $E_\pm(P)=2\sec l$, and the equilateral V's of side $\sec l$ are the only shortest paths with reflections.
\item If $q\le q_*$ or $a=30^\circ$, the same holds for $E_+$. If $a<30^\circ$ and $q>q_*$, then
$E_+(P)=F(t)<2\sec l$, where $t=\min(t_0,60^\circ-2a)$ and $t_0$ is the unique zero of $F'$ in $(0^\circ,1.5^\circ)$. The direct shortest paths are the
two-link paths along
\[
 u=r\bigl(\e(0)+y\,\e'(0)\bigr),\qquad v=r\bigl(\e(f+a)+x\,\e'(f+a)\bigr)
\]
in either order, up to direct motions, reversal and parametrisation. Their two links have unequal lengths, and no
mirror image of a direct shortest path is a direct shortest path.
\end{enumerate}
\end{theorem}

For example, at $a=29^\circ$, $q=6^\circ$ ($r=1.0600461938$) the threshold is $q_*=4.4750217011^\circ$,
$t=0.8101885345^\circ$, $E_+=2.1494878121$ and $E_\pm=2.1495724810$. At $a=30^\circ$ the formula gives
$q_*=4.1066^\circ$, below the top $q=6.5^\circ$ of $\mathcal S$, but there the cap $60^\circ-2a$ is $0$, so $t=0$ and
$F(0)=2\sec l$: the conventions separate strictly only for $a<30^\circ$. The region $\mathcal S$ meets $\mathcal R$ in
$[26,30]\times[0,2.5]$, and there $q_*>2.5^\circ$.

\subsection{Clipped corners}

For $(a,q)\in\mathcal R$ put
\[
 A(a,q)=(T-r)\sin a+\frac{r-1}2,\qquad D_2(a,q)=\max\Bigl\{A,\ T\sin\frac a2\Bigr\}.
\]
The line $X-Y=D$ is perpendicular to $n_1-n_2$. It cuts off the acute corner $(X,Y)=(\tfrac12,-\tfrac r2)$, where
$X-Y=\tfrac{1+r}2$, when $D<(1+r)/2$, and leaves the obtuse corners, where $|X-Y|=\tfrac{r-1}2$, when $D>(r-1)/2$; the
line $X-Y=-D$ cuts off the other acute corner.

\begin{theorem}\label{thm:clip}
Let $(a,q)\in\mathcal R$ and let $F$ be a closed convex set with either
\begin{align*}
 &P\cap\{X-Y\le D\}\subseteq F\subseteq P &&\text{and } D\ge A, \quad\text{or}\\
 &P\cap\{|X-Y|\le D\}\subseteq F\subseteq P &&\text{and } D\ge D_2 .
\end{align*}
Then $E(F)=2\sec l$, with or without reflections. The shortest escape paths of $F$ are exactly those of $P$, in the
second case provided $D>T\sin(a/2)$.
\end{theorem}

\begin{corollary}\label{cor:universal}
On all of $\mathcal R$, $D_2<0.55$. Hence the pentagon $P\cap\{X-Y\le 0.55\}$, the hexagon $P\cap\{|X-Y|\le0.55\}$,
and every convex forest between the hexagon and $P$, have escape length $2\sec l$ and the V as their only shortest
paths. None of them is fat.
\end{corollary}

At $(a,q)=(30^\circ,2.5^\circ)$, $D_2=0.5485291251$. Table~\ref{tab:values} lists sample values. The thresholds are
sharp for the method:

\begin{proposition}\label{prop:sharp}
Let $(a,q)\in\mathcal R$. If $D<A$, there is a path of length less than $T$ that fits in the interior of $P$ at some
orientation but fits in the interior of $P\cap\{X-Y\le D\}$ under no translation at that orientation. If
$D<T\sin(a/2)$, the same holds for $P\cap\{|X-Y|\le D\}$.
\end{proposition}

Proposition~\ref{prop:sharp} does not say that $E(F)<T$ for a deeper cut: a path that fails at one orientation may
fit at another.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrllll@{}}
\toprule
$a$ & $q$ & $r$ & $E=2\sec l$ & $A$ & $D_2$ \\
\midrule
$15$ & $0$ & $1$ & $2.16478440058$ & $0.30146839$ & $0.30146839$ \\
$15$ & $2$ & $1.02935390684$ & $2.19789573909$ & $0.31711783$ & $0.31711783$ \\
$19$ & $3.75$ & $1.05024262367$ & $2.19355479216$ & $0.39734734$ & $0.39734734$ \\
$20$ & $3.75$ & $1.04887776051$ & $2.18504852788$ & $0.41303217$ & $0.41303217$ \\
$25$ & $3.75$ & $1.04220372148$ & $2.14590462797$ & $0.48754602$ & $0.48754602$ \\
$30$ & $0$ & $1$ & $2.07055236082$ & $0.53527618$ & $0.53589838$ \\
$30$ & $2.5$ & $1.02367479822$ & $2.09705825028$ & $0.54852913$ & $0.54852913$ \\
\bottomrule
\end{tabular}
\caption{Sample values in width units (the narrower strip has width one). $A$ is the least one-sided cut depth and
$D_2$ the least two-sided depth of Theorem~\ref{thm:clip}.}
\label{tab:values}
\end{table}

\section{Sorted paths}\label{sec:sorted}

This section collects the reduction used throughout; angles are in radians. A compact curve fits in the interior of
$P$ under a translation exactly when its projection on $n_1$ is shorter than $1$ and its projection on $n_2$ is
shorter than $r$, since the two offsets can be prescribed independently. Write $w(t)$ for the length of the
projection on $\e(t)$, the width of the curve in direction $t$, which is $\pi$-periodic. Rotating the curve instead of
the forest, a curve escapes $P$ under direct motions if and only if
\begin{equation}\label{eq:escape}
 w(t)\ge1\quad\text{or}\quad w(t+a)\ge r\qquad\text{for every }t ,
\end{equation}
and under all motions if this also holds with $-a$ in place of $a$. This is Amano's restatement for the
rhombus~\cite{Amano} with two levels. Both rules are monotone under pointwise increase of $w$ and invariant under
rotation.

\subsection{Sorting}

Let $I=[-\pi/2,\pi/2]$. Parametrise a rectifiable competitor by arclength and rotate it so that its displacement
points along the positive horizontal axis (any axis if the displacement is zero). For $t\in I$ the net projection
on $\e(t)$ is nonnegative, so the positive variation of the projection dominates its range $w(t)$. Reflect every
velocity with negative horizontal component in the vertical axis. This keeps the net height zero, and for $t\in I$ it
can only increase each projection, because the horizontal part of $\e(t)$ is nonnegative. Let $\nu$ be the
resulting measure of velocity angles in $I$, of total mass equal to the length, and traverse the velocities in
decreasing angle. For $t\ge0$ the positive projections then form an initial block and for $t\le0$ a final block, so
the width of the sorted path is exactly its positive variation:
\begin{equation}\label{eq:H}
 H(t)=\int(\cos(\phi-t))_+\,d\nu(\phi)\qquad(t\in I),
\end{equation}
and $H\ge w$ on $I$. Hence the sorted path escapes whenever the competitor does, under either convention, and has the
same length. Integrating one velocity gives $\int_I(\cos(\phi-t))_+\,dt=1+\cos\phi$, so
\begin{equation}\label{eq:length}
 \operatorname{length}=\int_IH(t)\,dt-H(0).
\end{equation}
The width of any path is Lipschitz with constant its length, being a maximum of dot products of chords.
Rearranging the links of a polygonal path in angular order, with every width dominated, goes back to
Zalgaller~\cite[Lemma~1]{Zalgaller}, who combined it with compactness to obtain a convex minimiser for the strip; the
reflection in the vertical axis, the measure form below and the classification of Section~\ref{sec:optimizers} are
added here.

\begin{lemma}[existence]\label{lem:exist}
Under either convention, $P(a,r)$ has a shortest escape path, and some shortest path is sorted.
\end{lemma}

\begin{proof}
Two sides of an equilateral triangle of side $2/\sqrt3$ have every width at least $1$, since every line direction is
within $\pi/6$ of a side, so the escape length is at most $4/\sqrt3<3$. Take a minimising sequence with one endpoint
at the origin and constant speed on $[0,1]$. It is equicontinuous and bounded, so a subsequence converges uniformly.
Length is lower semicontinuous, and the closed conditions~\eqref{eq:escape} pass to uniform limits. Sort the limit.
\end{proof}

\subsection{Which functions are sorted widths}

\begin{lemma}[realisation]\label{lem:real}
A continuous $H$ on $I$ has the form~\eqref{eq:H} for a measure $\nu$ on $I$ with zero net height if and only if
\begin{enumerate}
\item $\mu=H''+H$ is a nonnegative finite measure on the open interval, in the distributional sense;
\item $H(-\pi/2)=H(\pi/2)$ and $H'_-(0)\le0\le H'_+(0)$;
\item $\lambda=H'_+(-\pi/2)-H'_-(\pi/2)-H(0)\ge0$.
\end{enumerate}
The measure is then unique, $\lambda$ is its mass at angle $0$, and $\nu$ recovers a sorted path in which constant
pieces of $H$ give circular arcs and atoms of $\mu$ give straight links.
\end{lemma}

\begin{proof}
For one velocity of angle $\phi\ne0,\pm\pi/2$ the kernel $k_\phi(t)=(\cos(\phi-t))_+$ satisfies $k''+k=\delta$ at its
zero $t=\phi\mp\pi/2$ inside $I$ (for $\phi\gtrless0$); the horizontal kernel $\cos t$ has no curvature; the upward
and downward vertical kernels $(\pm\sin t)_+$ have a unit derivative jump at $0$. So every $H$ of the
form~\eqref{eq:H} satisfies~1. The endpoint values differ by $\int\bigl((\sin\phi)_+-(-\sin\phi)_+\bigr)d\nu$, the net
height, which gives the first half of~2; the one-sided derivatives at $0$ omit the upward and the downward vertical
mass respectively, which gives the second. For each kernel the functional in~3 is $1$ when $\phi=0$ and $0$ otherwise
(for $0<\phi<\pi/2$ it is $0-(-\cos\phi)-\cos\phi$), so $\lambda$ is the horizontal mass.

Conversely, put the mass $d\mu(t)$ at angle $t+\pi/2$ for $t<0$ and at $t-\pi/2$ for $t>0$; split the atom of $\mu$
at $0$ into upward mass $-H'_-(0)$ and downward mass $H'_+(0)$; and put mass $\lambda$ at angle $0$. The resulting
$\widetilde H$ has the same curvature measure as $H$ on the open interval, so $\widetilde H-H=\alpha\cos t+\beta\sin t$.
The functional in~3 applied to $\alpha\cos t+\beta\sin t$ gives $\alpha$, and it takes the value $\lambda$ on both
$\widetilde H$ and $H$, so $\alpha=0$. Let $Y$ be the net height of the new measure. Its left derivative at $0$ is
$Y+H'_-(0)$, so $\beta=Y$; the endpoint difference gives $2\beta=Y$. Hence $\beta=Y=0$.
\end{proof}

In a chart of length less than $\pi$ centred at $c$, dividing by $\cos(t-c)$ and changing variable to
$\tan(t-c)$ turns condition~1 into ordinary convexity. So a maximum of two functions satisfying~1 satisfies~1, the
harmonic $H(x)\cos(u-x)+H'_\pm(x)\sin(u-x)$ through a point with a one-sided slope lies below $H$ on such a chart, and
a patch that agrees in value at its ends and has upward derivative jumps there preserves~1. Any finite set of such
patches away from $0$ and $\pm\pi/2$ preserves all three conditions. We call these \emph{local replacements}.

\subsection{Finitely many pieces}

\begin{lemma}[root rule]\label{lem:roots}
Let a sorted shortest path have width $H$. Suppose $I$ is divided into at most $M$ closed intervals, each with an
assigned constant floor in $\{0,1,r\}$ that $H$ meets, such that every width meeting these floors satisfies the escape
rule. Then some shortest path has a width made of at most $K=6(2M+2)$ pieces, each a constant in $\{0,1,r\}$ or a
harmonic $\alpha\cos t+\beta\sin t$, and the escape length is the least value of~\eqref{eq:length} over the finitely
many semialgebraic families of such piecewise functions that pass Lemma~\ref{lem:real} and the escape rule.
\end{lemma}

\begin{proof}
Subdivide $I$ at all endpoints of the floor intervals and at $0$; at most $2M+2$ pieces result. On each piece replace
$H$ by the maximum of the floor and the two inward supporting harmonics from the ends of the piece. This lies below $H$,
agrees with it in value and inward slope at both ends, and so is a local replacement; it keeps $H(0)$ and cannot
increase the integral, so by minimality it equals $H$. Two different harmonics cross at most once on a piece, and a
harmonic meets a constant at most twice on an interval of length at most $\pi/2$, so each piece splits into at most six
parts.

Parametrise the breaks by $z=\tan(t/2)$ in increasing order and take separate unknowns $\alpha,\beta$ for each harmonic.
Equal join values, nonnegative derivative jumps, the conditions of Lemma~\ref{lem:real} and the escape rule in every
direction are polynomial conditions with real quantifiers in these unknowns and in $\cos a,\sin a,r$, using
$\e(t)=(1-z^2,2z)/(1+z^2)$ and a fixed rotation by $a$. By~\eqref{eq:length} the length is
\begin{equation}\label{eq:G}
 G=-H(0)+\sum_{\text{harmonic}}\bigl[\alpha\sin t-\beta\cos t\bigr]_{t_0}^{t_1}+\sum_{\text{constant }c}2c\bigl(\arctan z_1-\arctan z_0\bigr),
\end{equation}
whose gradient in the unknowns is rational. Decompose each feasible set into finitely many connected smooth
semialgebraic cells, by the cylindrical construction with square-free parts of the products of the defining
polynomials, so that ordered real roots are smooth over each base cell. On each cell impose the vanishing of the
derivatives of~\eqref{eq:G} along the cell, decompose the stationary set again, and take one real-root sample per
cell. $G$ is constant on each connected stationary cell, a minimiser exists by Lemma~\ref{lem:exist} and lies in the
stationary set of its cell, and every sample is feasible, so the least sample value is the escape length. Its sample
gives a sorted shortest path by Lemma~\ref{lem:real}.
\end{proof}

\section{Proof of Theorem~\ref{thm:finite}}\label{sec:finite}

By Lemma~\ref{lem:roots} it suffices to produce, for every $(a,r)$ and convention, finitely many labelled intervals
as in that lemma, with $M$ computable from $(a,r)$. For $r\ge Z$ the strip solution is optimal
(Section~\ref{sec:results}); the prescription tests $r\ge3$ instead, with the single floor $H\ge1$, so assume
$1\le r<3$. Take a sorted shortest path with
width $H$, extended to a $\pi$-periodic function. It is $3$-Lipschitz.

\subsection{The orbit}

Search for the least $m\ge1$ such that either $ma\equiv0\pmod\pi$, or the directions $0,2a,4a,\dots,2ma$ modulo $\pi$
cut the circle into acute gaps whose sines are below $0.0025$. The test is algebraic: the multiples come from powers
of the rotation matrix of $2a$, the ordering of unit vectors is decided by signs of coordinates and determinants, and
gap sines are cross products. Such gaps are shorter than $0.0025\pi/2<0.005$, which is all that is used below. For
irrational $a/\pi$, pigeonhole gives a nonzero multiple of $2a$ arbitrarily close to $0$ modulo $\pi$, and its
repetitions form such a mesh, so the search stops; for rational $a/\pi$ the exact return suffices. The cells below
are obtained by halving arcs with unit-vector bisection, bounding each cell through its sine in the same way, and
splitting further at the inverse images of the axes.

Subdivide $I$ into intervals $J$ so small that the translates $J+ja$, $|j|\le2m+3$, are disjoint modulo $\pi$ unless
identical, no axis lies in their interiors, $|J|<0.001$, and $|J|<(r-1)/10$ if $r>1$. Let $L_0$ be their number. Fix
one $J$, one sign of the shift and one requirement~\eqref{eq:escape} on $J$. Call a test $H(\cdot+ja)\ge c$
\emph{varying} on an open interval if on it there is both a point with $H(\cdot+ja)<c$ and a point with equality. A test
that is not varying lets us give the requirement a single label on the whole interval, the test itself or its partner.
Extend from the chosen requirement through all requirements both of whose tests vary. A translate cannot vary at both
$1$ and $r>1$, since its oscillation on $J$ is at most $3|J|<r-1$; for $r=1$ use one floor per translate. So the
graph lies on the shift orbit with alternating levels $1,r$.

The graph cannot run $2m$ consecutive steps from the starting unit test in either direction. Otherwise every
$H(\cdot+2ja)$, $0\le j\le m$, equals $1$ somewhere in $J$, so every direction is within $0.0035$ of a point where
$H=1$ and $|H-1|<0.02$ everywhere. But condition~3 of Lemma~\ref{lem:real} makes the two inward endpoint slopes sum to
at least $H(0)>0.98$, so one of them is at least $0.49$, and the supporting harmonic at distance $0.3$ gives
$H\ge0.98\cos0.3+0.49\sin0.3>1.02$ there. In the return case the orbit is finite anyway. So the graph has at most
$n=4m+5$ vertices $H_i=H(\cdot+j_ia)$, with levels $c_i\in\{1,r\}$ and deficits $d_i=(c_i-H_i)_+$.

Slots dipping at one point are independent, since adjacent dips would break a requirement. For $r>1$ a slot lowered
from level $r$ stays above $1$, and a slot varying at $1$ is below $r$ throughout, so lowering a slot can only
endanger its neighbours in the graph. A test that is not varying and is adjacent to a varying slot holds everywhere,
because of the dip of the latter.

\subsection{A bound on complete blocks}

Put
\[
 C=3n,\quad \tau=10^{-10}/C,\quad \epsilon=10^{-6}\tau,\quad M_0=10^{30}C^3,\quad k=3+\lceil C/\epsilon\rceil,\quad
 B_0=10(M_0+6)^{2k}.
\]
A \emph{complete block} is a closed subinterval in whose interior every vertex has five points, in increasing order,
with dip indicators $0,1,0,1,0$. We show that there are fewer than $B_0$ complete blocks with disjoint interiors.

Suppose not. Nest intervals to depth $2k$: at each step keep aside the first three and last three blocks of the parent
list, split the rest into $M_0$ consecutive groups of the next size $10(M_0+6)^{j-1}$, and take as child the shortest
span of a group. Its length is at most $1/M_0$ of the parent trimmed by the six reserved blocks. One of the two
reserved margins is at least a third of the trimmed length, so at least $k$ steps have the long margin on the same
side; reversing the parameter if needed, it is the left. Let $T_0$ be the right end of the innermost interval and use
its last two blocks as a common terminal region. At a chosen step let $B$ be the left end of the child and
$\delta=T_0-B$; then $\delta\le4(T_0-x)/M_0$ for every $x$ up to the first three blocks of the parent. Write
\[
 q(z)=1-\cos z,\qquad D(u)=\sum_id_i(u),\qquad \mathcal A(u)=D(u)/q(T_0-u).
\]
Before the last block, $d_i(u)\le c_iq(T_0-u)$, by the support at a later entry into a dip of value $c_i$ with
nonpositive right slope, so $\mathcal A\le C$.

\emph{Local replacement.} At a point $t<B$ choose a nonempty set $S$ of slots dipping at $t$, each having met its floor
earlier. For $i\in S$ take a lowest point $x$ between the last entry into the current dip and $t$ (left slope
nonpositive), and a point $y$ at an interior minimum of a dip between two non-dips in the penultimate block (right
slope nonnegative). On $[x,y]$ replace $H_i$ by the maximum of its left support at $x$, its right support at $y$ and
the constant $1$ for a slot of level $r>1$ ($0$ for a unit slot), and raise every neighbour to its floor on the same
interval. These are local replacements, the selected slots are independent, and a common neighbour is paid once.
Before $t$ nothing is lost, since the selected dips continue to $t$; after $B$ the loss is at most $C\delta^3$. For
$t\le u\le B$ the new deficit of $i\in S$ is at least $\min(d_i(t),c_iq(B-u))$, and $q(T_0-u)-q(B-u)\le\delta(T_0-u)$,
so the saving per unit angle is at least
\begin{equation}\label{eq:saving}
 \sum_{i\in S}\min\bigl(d_i(t),c_iq(T_0-u)\bigr)-D(u)-C\delta(T_0-u),
\end{equation}
where $D$ may omit slots outside $S$ and its neighbours, and until the first selected exit there are no neighbour costs.
We use
\[
 0.499z^2\le q(z)\le z^2/2,\qquad\tan(z/2)\le0.501z\qquad(0\le z\le0.1).
\]

\emph{Seed.} In the first chosen parent take $t$ at a dip minimum of a single slot between two non-dips of its second
block, with $x=t$, and let $R=T_0-t$. The deficit after replacement is at least $q(\min(u-t,B-u))$ on $[t,B]$, hence at
least $R^2/192$ on $[t+R/8,t+R/4]$, because $q(z)\ge z^2/3$ and $B-t\ge R/2$. If $\mathcal A\le10^{-5}$ on $[t,B]$ the
saving is at least $R^3(1/1536-10^{-5})-C\delta^3>0$, which is impossible. So $\mathcal A>10^{-5}$ at some point no
later than the start of the child, and every slot has met its floor before it.

\emph{Increase.} Take that point, or its successor from the previous step, as $t$; put $R=T_0-t$ and
$\mu_i=d_i(t)/q(R)$. Suppose $\mathcal A(u)\le\mathcal A(t)+\epsilon$ on $[t,B]$.

If some $\tau\le\mu_i\le0.9c_i$, select all dipping slots. Each minimum in~\eqref{eq:saving} is at least
$\mu_iq(T_0-u)$, and for the indicated slot the excess is at least $0.1\tau q(T_0-u)$ when $R/2\le T_0-u\le0.6R$, since
there $q(T_0-u)/q(R)\le0.54$. Integrating gives saving at least $R^3(\tau/1200-\epsilon-8C/M_0)>0$.

Otherwise select the slots with $\mu_i>0.9c_i$; their total level $W$ satisfies $\mathcal A(t)\le W+C\tau$, so the set is
nonempty. Let $b$ be the earliest exit from one of these dips and $R_b=T_0-b$; the exit occurs by the first block of
the parent, so $\delta\le4R_b/M_0$. The exiting slot dips again before $T_0$, so its supporting harmonic gives
$H_i'(b+)\le c_i\tan(R_b/2)$ and, used backwards,
\[
 d_i(u)\le c_i\bigl(q(b-u)+0.501R_b\sin(b-u)\bigr)\qquad(t\le u\le b).
\]
At $u=t$, with $\rho=R_b/R$, this and $d_i(t)>0.9c_iq(R)\ge0.4491c_iR^2$ give
$0.4491<\tfrac12(1-\rho)^2+0.501\rho(1-\rho)=\tfrac12-0.499\rho-0.001\rho^2$, so $\rho<0.102$. For
$b-R_b/8\le u\le b$ the old deficit is at most $0.08c_iR_b^2$ and the new one at least
$c_iq(B-u)\ge(0.499-4/M_0)c_iR_b^2$, using $0.9q(R)>q(9R_b/8)$, and no neighbour has been raised there. So the saving
before $b$ is at least $R_b^3/40$, and after $b$ every minimum in~\eqref{eq:saving} is $c_iq(T_0-u)$. The total saving
is at least $R_b^3(1/40-\epsilon-C\tau-8C/M_0)>0$.

Both cases contradict minimality. So each chosen step raises $\mathcal A$ by more than $\epsilon$ at some point by $B$,
which contradicts $\mathcal A\le C$ by the $k$-th step.

\subsection{From blocks to labels}

If an open interval contains no complete block, some vertex lacks the five-point pattern throughout, and its dip
indicator has at most five alternating runs, since either alternating string of length six contains the pattern. Cut
into at most five open intervals where it is constant. A dipping constant forces all its neighbours to meet their
floors, and they are removed with it; a non-dipping constant protects its edges and is removed. The same argument
applies to the remaining varying graph, and a removed neighbour supplies its floor throughout.

In general, let $p<B_0$ be the size of a maximal ordered family of complete blocks with disjoint interiors, and let
$z_j$ be the infimum of the last right end attainable by $j$ such blocks. Cutting at $z_1\le\dots\le z_p$ leaves open
intervals with no complete block, since a block inside one of them could be appended. Inducting on the number of
vertices, at most $(5B_0)^n$ subintervals of $J$ carry fixed labels for the chosen requirement; the endpoint
inequalities follow by continuity. Over all cells and signs this gives $M\le2L_0(5B_0)^n$ labelled intervals, and
Lemma~\ref{lem:roots} with $K=6(2M+2)$ proves Theorem~\ref{thm:finite}. Nowhere did we assume that the set of dips of
the competitor is finite.

\section{Proof of Theorem~\ref{thm:optimizers}}\label{sec:optimizers}

Take any shortest path and align its net displacement horizontally. If a set of positive length of velocities has
negative horizontal component, deleting that component saves length, keeps vertical balance and weakly increases
every projection on $I$; sorting would then give a shorter escape. So all velocity angles lie in $I$. The displacement
is not zero: otherwise only vertical velocities with zero net height remain, and a vertical segment as long as the
vertical range has the same widths and is shorter. Let $w$ be the width and $H\ge w$ its positive variation, the
sorted optimum width.

\emph{Separation.} For two distinct angles in the support of the velocity law there is a direction $t$ with $w(t)=H(t)$
on which the two velocities have strictly opposite projection signs. Indeed, for unit vectors $u,v$ at these angles,
$F(t)=(u\cdot\e(t))_++(v\cdot\e(t))_+-((u+v)\cdot\e(t))_+$ is nonnegative and positive exactly at strict separation. If
it vanished on the compact contact set $\{w=H\}$, choose $\eta$ with $4\eta<2-|u+v|$ and a neighbourhood of the contact
set on which $F<\eta/2$. Replace small equal masses $h$ near the two angles by their resultant: this saves more than
$4\eta h$ in length and loses less than $\eta h$ of variation on the neighbourhood. Add a strip path scaled by $\eta h$,
of length less than $3\eta h$, which supplies variation at least $\eta h$ in every direction; off the neighbourhood
$H-w$ has a positive minimum, so for small $h$ the result still escapes and is shorter after sorting. This is
impossible.

\emph{Blocks.} At a contact with positive net projection the positive velocities occupy an interval of time free of
negative ones, up to null sets, because the range equals the whole positive variation there; with zero net projection
this holds for at least one of the two signs. Let $\Theta_+,\Theta_0,\Theta_-$ be the sets of times with positive, zero and negative velocity angle.
For a cut of the positive angles into a lower set (containing $\Theta_-\cup \Theta_0$) and an upper set, both of positive
measure and the lower set containing positive-angle mass or horizontal mass, let $\alpha<\beta$ be the
essential supremum of the lower angles and the essential infimum of the upper ones. Separation gives a contact
$t=\gamma-\pi/2$ with $\alpha<\gamma<\beta$; on it every lower angle projects positively and every upper angle
negatively, so the lower set is a time interval. Coincident $\alpha=\beta$ is handled by approximation from the open
side, and the sign-reversed statement holds for cuts of the negative angles.

If one of $\Theta_+,\Theta_-$ is null, vertical balance makes the path straight. If $\Theta_0$ has positive measure, $\Theta_-\cup \Theta_0$ and
$\Theta_+\cup \Theta_0$ are intervals and $\Theta_-,\Theta_+$ sit at opposite ends. If $\Theta_0$ is null, at least one of $\Theta_+,\Theta_-$ is an interval. Apply
separation to the innermost negative and positive support angles; when these coincide at $0$ as limits, apply it
instead to sequences of negative and of positive support angles tending to $0$. Each separating direction sees $\Theta_+$
or $\Theta_-$ positively, according to its side of the vertical, except on sets whose measure tends to zero (at the
vertical itself use the zero-net case above). Pass to a subsequence on which this side is fixed and the endpoints of
the resulting time intervals converge. Along it, the intersection of each interval with the set of the opposite sign
has measure tending to zero, and so does the part of the chosen sign outside it; so the limit interval equals
$\Theta_+$ or $\Theta_-$ up to a null set. If $\Theta_-$ is an interval and
contains two different angles, a cut between them gives an interval containing $\Theta_+$ and excluding part of $\Theta_-$, so $\Theta_+$
lies on one side of $\Theta_-$; then countably many cuts order each side monotonically, giving the sorted order or its
reverse. If $\Theta_+$ lies on both sides of $\Theta_-$, then $\Theta_-$ is a single direction, and the cuts put the smaller positive
angles nearer to $\Theta_-$ on each side. This is the exceptional order of the theorem, with the signs interchanged in the
other case.

\emph{The test.} Write $P_1,P_2$ for the two fan displacements and $N$ for the straight link, with $P_1+P_2$ fixed. On
the half of $I$ of the fan's sign the width of the exceptional path is the range of the four projections of
$0,P_1,P_1+N,P_1+N+P_2$; on the other half the positive block is contiguous and the width is the sorted $H$. A split
is admissible exactly when these widths pass the escape rule. The attainable $P_1$ are the vectors with
$z\cdot P_1\le\int(z\cdot\e(\phi))_+\,d\nu_{\rm fan}(\phi)$ for every unit $z$: the zonoid of the fan measure,
whose support function is this integral~\cite[Theorem~2.1]{KM}; attainment uses Carath\'eodory's theorem in the plane
and mixing of submeasures. The set is semialgebraic in $P_1$ and the data of the path. Indeed the proof of
Theorem~\ref{thm:finite} applies to the sorted form of any shortest path, so its width is made of finitely many
constants and harmonics. So the curvature measure $\mu=H''+H$ is a finite sum of atoms and of constant densities on
arcs, and the velocity measure $\nu$, which Lemma~\ref{lem:real} recovers from $\mu$ by the shifts $t\mapsto t\pm\pi/2$,
the splitting of the atom at $0$ into vertical atoms and the horizontal atom $\lambda$, is a finite sum of the same
kind. The support function is then a finite sum of terms $m\,(z\cdot\e(\phi))_+$ and
$c\int_{\phi_0}^{\phi_1}(z\cdot\e(\phi))_+\,d\phi$, each a polynomial in the coordinates of $z$, of $\e(\phi)$ and of
$\e(\phi_0),\e(\phi_1)$ on finitely many pieces cut out by sign conditions, so the defining condition is a
first-order formula over the reals and the set is semialgebraic by the Tarski--Seidenberg theorem. This proves
Theorem~\ref{thm:optimizers}.

\section{A projection bound}\label{sec:measure}

For the explicit theorems we use the measure bound of~\cite[Section~3]{PaperB}, a form of Amano's weighted-width
bound~\cite[Lemma~4]{Amano} close in spirit to the summation by parts of Temerev and Doria~\cite{TD}. With the
displacement horizontal, let $\theta_1\le\dots\le\theta_n$ lie in $[-90^\circ,90^\circ]$ and carry masses $m_i\ge0$
and levels $b_i\le w(\theta_i)$. Then
\begin{equation}\label{eq:measure}
 \sum_i m_ib_i\ \le\ \text{length}\cdot\max_{\text{prefix or suffix }S}\Bigl|\sum_{i\in S}m_i\e(\theta_i)\Bigr| ,
\end{equation}
because for a unit velocity the directions with positive projection form a prefix, a suffix, all or none. The bound is
unchanged by a common rotation of the $\theta_i$ that keeps them in the displacement half-plane. If the maximum is one,
equality forces almost every velocity to be aligned with a prefix or suffix sum of norm one, and the positive variation
to equal $b_i$ at every $\theta_i$ of positive mass.

\emph{Pairs.} For a window $[h,h+a]$ the closed sets $\{t:w(t)\ge1\}$ and $\{t:w(t+a)\ge r\}$ cover it
by~\eqref{eq:escape}. The first is not empty: otherwise the second contains $h$, so $w(h+a)\ge r\ge1$ and $h+a$ lies in
the first. If both are nonempty they meet, since the window is connected. So the window contains a \emph{pair}
$t,t+a$ with levels $1$ and $r$, or both its ends are good at level one (a \emph{fallback}). If the vertical, the
direction perpendicular to the displacement, is bad ($w(90^\circ)<1$), the window ending at $90^\circ$ gives a pair with
$t<90^\circ$; reducing $t+a$ by $180^\circ$ gives two \emph{outer contacts} inside the displacement half-plane,
$180^\circ-a$ apart, with levels $r$ and $1$.

\section{Proof of Theorem~\ref{thm:large}}\label{sec:large}

Let $60^\circ\le a\le90^\circ$. Maximising the length of a vector with projections at most $1$ and $r$ on $n_1,n_2$
gives the diameter $D$, attained with opposite signs at the two bounds. So a segment of length $D$ escapes in both
conventions, and every shorter segment fits. Also $D^2-(r+2c)^2=(rc+2c^2-1)^2/s^2$ and $Dc>1$ is equivalent to
$rc+2c^2>1$, so $B\le D$, with equality exactly when $Dc\le1$.

\emph{The strip lemma.} Let $b\in(16^\circ,17^\circ)$ solve $2\sin b=(4\cos^2b-1)/(4\cos^2b+1)$ and put
$k=90^\circ-2\arctan(1/(2\cos b))$, so $\sin k=2\sin b$ and $Z=2(\cos k+k-b)$ with $k-b$ in radians. Zalgaller's path
in sorted form has, at positive angles, a link of length $\tan b$ at $90^\circ-b$, unit density on
$[90^\circ-k,90^\circ-b]$ and a link of length $\tan((90^\circ-k)/2)$ at $90^\circ-k$, followed by the mirror image.
Unit density on $\pm[b,k]$ and atoms $\cos k$ at $\pm90^\circ$ in~\eqref{eq:measure} prove that every curve with all
widths at least one has length at least $Z$; equality holds only for this path up to motions, by Schaer's uniqueness
theorem~\cite{Schaer}.

\emph{Vertical bad, direct.} Rotate so the outer contacts are $0$ and $180^\circ-a$. If $Dc\le1$, masses
$(r+c)/(s^2D)$ and $(1+rc)/(s^2D)$ sum to the unit vector with projections proportional to $r,1$, their weighted
levels sum to $D$, and the larger mass is at most one exactly when $Dc\le1$; so the length is at least $D$. If $Dc>1$,
masses $1$ and $2c$ sum to $\e(180^\circ-2a)$ with weighted levels $r+2c$. For attainment when $r+2c\le Z$: then
$a<65^\circ$, since $B>1/c$ and $\cos65^\circ<1/2.28$. A link of length $1/c$ at angle $180^\circ-2a$ covers level $1$ on
$[0,180^\circ-a]$, being within $a$ of either end; the displacement has projection $r$ at $0$ and at least
$\cos(3a-180^\circ)/c\ge2\cos15^\circ>r$ at $a$, and interpolation between two normals less than $180^\circ$ apart
covers $[0,a]$; every missing unit direction in $(180^\circ-a,180^\circ)$ shifts into $[0,a]$.

\emph{Vertical bad, reflected.} It suffices to take $D\le Z$. Put $\gamma=90^\circ-a/2$, $\alpha=\arccos(1/D)$ and
$\beta=2\gamma-\alpha$, so $0\le\beta\le\gamma\le\alpha<65^\circ$ and $\cos\beta=r/D$. Centre the good complement of
the bad component at $0$; its ends are unit contacts at $\pm(\gamma+t)$ and the two shifted contacts of level $r$ are
at $\pm(\gamma-t)$, with $0\le t\le90^\circ-\gamma$. If $t\le\alpha-\gamma$, the two $r$ contacts are at least $2\beta$
apart and masses $1/(2\cos\beta)$ on them give length at least $r/\cos\beta=D$. Otherwise masses $1,1,1,1$ give weighted
levels $2D(\cos\alpha+\cos\beta)$ against full and pair norms $4\cos\gamma\cos t$ and $2\cos t$, which are smaller since
$\cos\alpha+\cos\beta=2\cos\gamma\cos(\alpha-\gamma)$ and $2\cos\gamma\ge1$; the triple norm is handled in interval
arithmetic over $\gamma\in[45^\circ,60^\circ]$, $t\in[0^\circ,45^\circ]$, with masses $1,1,1,1$ or $1.3,1,1,1.3$.

\emph{Vertical good.} If every direction is good, the strip lemma gives $Z$. Otherwise a shifted bad direction gives a
chord of length at least $r$. Let $y$ be its vertical separation and $z$ the total length of the two tails outside
its parameter interval; $z\ge y$, since the net height is zero. If $z\ge1$ the length is at least $r+z\ge r+1$. If
$z<1$, the part between the chord's ends has vertical variation at least $2-z$, because a good vertical forces total
vertical variation at least $2$, and horizontal variation at least $\sqrt{r^2-y^2}\ge\sqrt{r^2-z^2}$; so the length is
at least $z+\sqrt{(2-z)^2+r^2-z^2}=z+\sqrt{r^2+4-4z}$, which is concave in $z$ and so at least
$\min(r+1,\sqrt{r^2+4})$ on $[0,1]$. In the direct case this is at least
$\min(B,Z)$: for $r<1.5$ because $B\le r+1$, and for $r\ge1.5$ because $\sqrt{r^2+4}>Z$. In the reflected case we may
take $2\le D\le Z$, since a good vertical already forces vertical variation at least $2$; the two shifted contacts of level $r$ are $2a$ or $180^\circ-2a$ apart in the displacement half-plane.
In the first case unit masses give $2r\ge D$. In the second, after reflecting the chart if needed, the contacts
$-90^\circ$, $-90^\circ+ha$, $90^\circ+ha-2a$, $90^\circ$ ($0\le h\le1$) with levels $1,r,r,1$ give length at least $D$,
certified in interval arithmetic with fixed masses at the two endpoint ratios $r=\sqrt3\sin a-\cos a$ and
$r=\tfrac{41}{20}\sin a-\cos a$ and extended by convexity of $D$ in $r$. For $D>Z$ decrease $r$ until $D=Z$.

\emph{Shortest paths.} Up to motions, reversal and parametrisation, and mirror images for the reversed forest, the
shortest paths are: segments of length $D$ for a diameter term; for the direct term $r+2c$ with $Dc>1$ and
$a>60^\circ$, one link of length $1/c$ at angle $180^\circ-2a$ together with total length $r+2c-1/c$ at angle $0$
divided arbitrarily before and after it; for $a=60^\circ$ with $Dc>1$ and $r+1\le Z$, and for $a=60^\circ$, $r=1$ in both
conventions, links at $-60^\circ,0^\circ,60^\circ$ of lengths $r-h/2,h,1-h/2$ with $(4/\sqrt3-2)r\le h\le2$, the
$-60^\circ$ part split freely when $h=2$; for $Z$, the strip path; at a tie, both families. We read these off the
equality cases.

\emph{Equality, vertical bad, direct.} If $Dc<1$ both masses are below one, and equality in~\eqref{eq:measure} leaves only the
sum direction: a segment. If $Dc=1$, the first mass is one. If the second is below one, the velocity at the contact
$0$ is also allowed; it projects negatively on $180^\circ-a$, where the sum velocity projects $1/D$ per unit length,
so the positive variation $1$ there puts the whole length $D$ in the sum velocity. (At $Dc=1$ the two-link path
degenerates, since $r+2c-1/c=0$.) Both masses equal one only at $a=60^\circ$, $r=1$, and there nonstraight equality
paths exist: this is the $60^\circ$ family, treated next. If $Dc>1$ and $a>60^\circ$ the unit sums allow only
$\e(0)$ and $\e(180^\circ-2a)$; the contact $180^\circ-a$ sees only the second positively, with positive variation $1$,
so that part has length $1/c$ and forms one block, and the horizontal length may be split around it. For $a=60^\circ$
the unit sums allow $-60^\circ,0^\circ,60^\circ$ after rotation, and the positive variations $r$ and $1$ at the two
contacts give the three lengths. If both outer velocities occur, each outer contact sees its own and the middle
velocity positively and the other negatively, so contiguity forces the stated order or its reverse, also for $h=0$;
if one is absent, the remaining contact makes the horizontal part one block, which is the split family at $h=2$. In
the three-block order $w(90^\circ)=\sin60^\circ\max(r-h/2,1-h/2)<r$, so $w(30^\circ)\ge1$, that is
$\cos30^\circ(1+h/2)\ge1$ and $h\ge4/\sqrt3-2$; then $r\le1.28$ gives $w(90^\circ)<1$, so $w(-30^\circ)\ge r$ and
$h\ge(4/\sqrt3-2)r$. Conversely, for such $h$ the widths at $-60^\circ$ and $-30^\circ$ are at least $r$ by the first
two links, the displacement covers $r$ at $-30^\circ$ and $0^\circ$ (as $h\ge r-1$) and $1$ at $30^\circ$, the last two
links cover $1$ at $30^\circ$ and $60^\circ$, interpolation fills each subinterval, and the missing interval shifts as
before.

\emph{Equality, vertical bad, reflected.} For $t<\alpha-\gamma$ the $r$ contacts are more than $2\beta$ apart and the bound is
strict if $\beta<60^\circ$; at $t=\alpha-\gamma$ with $\beta<60^\circ$ equality forces straight motion; $\beta=60^\circ$ means
$\gamma=\alpha=60^\circ$, the case $a=60^\circ$. For $t>\alpha-\gamma$ the certified bounds are strict.

\emph{Equality, vertical good.} If $r+1<\sqrt{r^2+4}$, equality needs $z=1$ and a straight chord part of length $r$ with $y=1$,
so the tails are vertical. Such a polygon has a bad direction whose shift needs width at least $r$, no chord is longer
than $r$, and finitely many vertex differences cannot realise the same largest width on an open interval; so there
is no equality; when $r+1\ge\sqrt{r^2+4}$ the bound $\sqrt{r^2+4}>Z$ is strict. In the direct diameter branch
we may take $D\ge2$, since otherwise the length is at least $2>D$; with $\alpha=\arccos(1/D)\le a$,
$r=\sin a\tan\alpha-\cos a\ge\sin\alpha\tan\alpha-\cos\alpha=D-2\cos\alpha\ge D-1$, so the chord bound $r+1$ is at
least $D$ and, as just shown, not attained. So a vertically good equality path has no bad direction, and it is a
strip path. In the
reflected case with contacts $2a$ apart, $2r\ge D$ is strict unless $a=60^\circ$, $r=1$, where length $2$ with
vertical variation $2$ forces a vertical segment of range one, which fits; the second case is certified strictly.
For $D>Z$ with reflections, the reduction of $r$ leaves only the strip path or a segment of length $Z$, and the
segment fits. This proves Theorem~\ref{thm:large}.

\section{Proof of Theorem~\ref{thm:noV}}\label{sec:noV}

For $a\ge60^\circ$ the shortest paths of Theorem~\ref{thm:large} contain no equilateral V: their consecutive
velocities differ by $60^\circ$ or by $180^\circ-2a<60^\circ$, and in the $60^\circ$ family the links at $\pm60^\circ$ are
never adjacent, since $h>0$.

Let $30^\circ<a<60^\circ$ and consider an equilateral V of side $R$. If $2R>Z$ the strip path is
shorter, so assume $2R\le Z<2\sec30^\circ$. Its width is $R$ times the largest $|\cos(t-\phi)|$ over the side
directions $\phi\in\{0^\circ,60^\circ,120^\circ\}$, so every width is at most $R$, and the width at $30^\circ$ is
$R\cos30^\circ<1$. If $R<1$ no width reaches $1$ or $r$, and the V does not escape. If $1\le R<r$ no width reaches
$r$, so every direction would have to be good at level one, which fails at $30^\circ$. So an escaping V has $R\ge r$; assume this. Put $l=\arccos(1/R)$ and $L=\arccos(r/R)<30^\circ$. The bad directions form
the open intervals of half-length $30^\circ-l$ centred at $30^\circ$ modulo $60^\circ$, and the directions of level $r$
the closed intervals of half-length $L$ about the multiples of $60^\circ$. Shifted by $\pm a$, the bad interval centred
at $30^\circ$ has its centre at distance $a-30^\circ$ from the nearest multiple of $60^\circ$ and must lie in one
interval of level $r$. So the V escapes, in either convention, if and only if $l+L\ge a$.

Lower $R$ to the value where $l+L=a$ (at $R=r$ the sum is $\arccos(1/r)<30^\circ$), and put $s=L\le a/2$. Then
$l=a-s$, $r=\cos s/\cos(a-s)$, and the reduced V has length $2/\cos(a-s)$. Let $\eta=90^\circ-a$ and
$W=\e(\eta)/\cos(a-s)$. The path with links at $60^\circ,0^\circ,-60^\circ$ of lengths $W_y/\sin60^\circ$,
$W_x-W_y/\sqrt3$, $W_y/\sin60^\circ$ has displacement $D_h=\cos(60^\circ-a)/(\cos30^\circ\cos(a-s))\ge\sec(a-s)$ and
length $W_x+\sqrt3W_y=2\cos(a-30^\circ)/\cos(a-s)$. It is symmetric, so its width is even. On $[0^\circ,30^\circ]$ the
width is at least $D_h\cos t$, which reaches $1$ up to $a-s$ and $r$ up to $s$. On $[30^\circ,90^\circ]$ it is at least
$W\cdot\e(t)$, which reaches $r$ on $[\eta-s,\eta+s]$ and $1$ on $[90^\circ-2a+s,90^\circ-s]$. The gap
$(90^\circ-s,90^\circ+s)$ shifts by $\pm a$ onto $\pm(\eta-s,\eta+s)$. A bad $v\in(a-s,90^\circ-2a+s)$ has
$v+a\in(2a-s,\eta+s)\subseteq[\eta-s,\eta+s]$ because $3a\ge90^\circ$, and $v-a\in(-s,90^\circ-3a+s)\subseteq[-s,s]$
for the same reason. By symmetry the path escapes with reflections, and it is shorter than the reduced V by the factor
$\cos(a-30^\circ)<1$. This proves Theorem~\ref{thm:noV}.

\section{Proof of Theorem~\ref{thm:V}}\label{sec:proofV}

\subsection{Upper bound}

Let the V have sides in directions $0^\circ$ and $120^\circ$ of length $\sec l$. As in Section~\ref{sec:noV}, $w\ge1$
within $l$ of the directions $0^\circ,60^\circ,120^\circ$ and $w\ge r$ within $L$ of them. The directions with $w<1$
form $(l,60^\circ-l)$ modulo $60^\circ$; since $l+L+a=60^\circ$ and $a\le30^\circ\le l+L$, the shift by $a$ lies in
$[60^\circ-L,60^\circ+L]$ and the shift by $-a$ in $[-L,L]$. So the V escapes under all motions. At the orientation where
$n_1$ makes the angle $l$ with the side of direction $0^\circ$, its projections are exactly $1$ and $r$, so it touches
all four sides of $P$ (Figure~\ref{fig:shapes}).

\subsection{Lower bound}

It suffices to prove $E_+\ge2\sec l$. On $\mathcal R$, $l\le24.5^\circ$, so $2\sec l<2.1985$. If $w(90^\circ)\ge1$ and
$w(0^\circ)\ge1$ the length is at least $\sqrt5$. If $w(90^\circ)\ge1>w(0^\circ)$, then $w(\pm a)\ge1$, and masses
$3,1,1,3$ at $-90^\circ,-a,a,90^\circ$ in~\eqref{eq:measure} give at least $8/\sqrt{13}>2.218$: the squared prefix
norms are $9$, $10+6\sin a$, $9+4\cos^2a$, $4\cos^2a$.

So the vertical is bad. Rotate so that the outer contacts of Section~\ref{sec:measure} are $E_0=-60^\circ-L$ and
$H_0=60^\circ+l$, and apply the window argument with right ends $-30^\circ+q$ and $30^\circ+q$. This gives, in
nondecreasing angular order,
\[
 E_0,\quad A'=-60^\circ+l+ax,\quad B'=A'+a,\quad C'=l+ay,\quad G'=C'+a,\quad H_0,\qquad -\tfrac12\le x,y\le\tfrac12 ,
\]
with levels $r,1,r,1,r,1$, except that in a fallback the parameter is $-\tfrac12$ and the level of $B'$ or $G'$ is $1$.
Put $t_i=b_i\cos l\in\{\cos l,\cos L\}$. By~\eqref{eq:measure} it suffices to find masses, not all zero, with
\begin{equation}\label{eq:six}
 \max_{\text{prefix or suffix }S}\Bigl|\sum_{i\in S}m_i\e(\theta_i)\Bigr|\ \le\ \tfrac12\sum_im_it_i
\end{equation}
for every $(a,q)\in\mathcal R$, every $x,y$ and every fallback pattern. This is the six-direction scheme
of~\cite[Section~4.2]{PaperB}, with unequal levels and fallbacks added.

\emph{Near the V.} Without fallbacks, let $R_0=\sin l/\sin L$ and take masses $j,p,R_0p,s,R_0s,k$ on
$E_0,A',B',C',G',H_0$ such that the first four vectors sum to $\e(-60^\circ)$ and the last four to $\e(60^\circ)$.
Taking determinants against the outer directions gives a $2\times2$ linear system for $p,s$ with positive entries.
Dotting the two sums with $\e(\mp60^\circ)$ and adding gives
\[
 \sum_im_it_i-2=(\cos l+R_0\cos L)\bigl(p(1-\cos ax)+s(1-\cos ay)\bigr) ,
\]
so the right side of~\eqref{eq:six} is at least $1$, with equality only at $x=y=0$. On a box of parameters one
certifies in interval arithmetic that the determinant and both Cramer numerators are positive, $j,k>0$, and every
other prefix and suffix has norm less than one:
\[
 s<2\cos(60^\circ+C'),\quad R_0s<-2\cos(60^\circ+G'),\quad R_0p<2\cos(60^\circ-B'),\quad p<-2\cos(60^\circ-A'),
\]
together with $|B'|,|C'|\le60^\circ$, $0<R_0p+s<1$, and $B'-E_0,\ H_0-C'\le90^\circ$.

\emph{Elsewhere.} On the remaining boxes and in every fallback pattern, masses are given at the corners of boxes in
$(a,q,x,y)$ and interpolated affinely in each variable, the method of~\cite[Section~3.4]{PaperB}. After a common
rotation every direction and every target argument is affine in each variable. Let $\delta$ be the least corner margin
in~\eqref{eq:six}. For each variable, rescaled to $[0,1]$, and each mass, let $U$ bound the mass, $J$ its change,
$T_\theta$ the change of its direction and $W$ the change of its target argument, in radians. Each projection of
$m\,\e(\theta)$ has second derivative at most $2JT_\theta+UT_\theta^2$ in absolute value, and
$(\tfrac12m\cos\tau)''=-m'\tau'\sin\tau-\tfrac12m\tau'^2\cos\tau\le JW$. A function with second derivative at most
$K$ is at least its linear interpolant minus $K/8$, so~\eqref{eq:six} holds on the box if
\begin{equation}\label{eq:budget}
 \delta>\frac18\sum_{\text{variables, masses}}\bigl(2JT_\theta+UT_\theta^2+JW\bigr).
\end{equation}

\subsection{Shortest paths}

At equality only the analytic certificate applies, with $x=y=0$. Equality in~\eqref{eq:measure} forces almost every
velocity to be $\e(-60^\circ)$ or $\e(60^\circ)$. Each outer contact sees only one of them positively, and all masses
are positive, so the positive variations at $E_0$ and $H_0$ are $r$ and $1$, and the lengths along the two velocities
are $r/\cos L=\sec l$ and $1/\cos l=\sec l$. The displacement projects positively on both outer directions, so at each
of them all positive motion lies between a minimum and a later maximum; so each velocity forms one block, and the path
is the V. The V escapes under reflections too, which gives the same shortest paths in that convention.

\section{Proof of Theorem~\ref{thm:chiral}}\label{sec:chiral}

The part $q\le2.5^\circ$ of $\mathcal S$ lies in $\mathcal R$ and $q_*>2.5^\circ$ there (for instance
$\sin(15^\circ-2.5^\circ)\sin60^\circ>\sin(17^\circ+2.5^\circ)\sin30^\circ$), so take $q\ge2.5^\circ$. As in
Section~\ref{sec:proofV} the vertical is bad.

\emph{Reflected.} Apply the pair argument with both signs of the shift. This gives outer pairs $E_r,H_1$ and $E_1,H_r$,
each of span $180^\circ-a$, so $(H_1-E_1)+(H_r-E_r)=(120^\circ+2l)+(120^\circ+2L)$. Either the unit pair spans at least
$120^\circ+2l$ or the $r$ pair at least $120^\circ+2L$; put $o=l$ or $L$ accordingly and centre on its midpoint. For
ordered contacts inside, every weighted sum has squared norm given by the diagonal terms plus pair terms with cosines
of separations at most $180^\circ$, so the norms may be estimated as though the outer contacts were $\mp(60^\circ+o)$.
Two more windows give $A=-60^\circ+L-ax$, $B=-l-ax$ with levels $r,1$ and $C=l+ay$, $G=60^\circ-L+ay$ with levels
$1,r$, with $x,y\in[\sigma-1,\sigma]$ and fallbacks at $\sigma-1$, where $\sigma=0.43$, $0.43$, $0.45$, $0.4$ on the
boxes $[26,27]\times[2.5,5.5]$, $[27,28]\times[2.5,6]$, $[28,30]\times[2.5,6]$, $[29,30]\times[6,6.5]$. With masses
$j,R_0p,p,s,R_0s,k$ and $R_0=\sin l/\sin L$ chosen so that the first and last four sums are $\e(\mp60^\circ)$, the
weighted levels satisfy
\[
 \sum m_it_i-2=(R_0\cos L+\cos l)\bigl(p(1-\cos ax)+s(1-\cos ay)\bigr)\ge0,
\]
and the other norms are checked as in Section~\ref{sec:proofV}; elsewhere the interpolation certificate applies. So
$E_\pm\ge2\sec l$, with equality only for the V as before; moving the outer contacts apart would shrink both unit sums
strictly.

\emph{Direct, the formula.} Rotate the outer contacts to $0$ and $180^\circ-a$, and apply the window argument to the
window whose left end is $120^\circ-a+k$, for the box-dependent $k$ of Table~\ref{tab:direct}. This gives $C=f$,
$G=f+a$ with levels $1,r$, $f=120^\circ-a+t$ and $k\le t\le k+a$, or a fallback with levels $1,1$ at $t=k$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrrr@{}}
\toprule
$a$ & $q$ & $k$ & $M$ & $P$\\
\midrule
$26$--$27$ & $2.5$--$4$ & $-18$ & $7$ & $2$\\
$26$--$27$ & $4$--$5.5$ & $-18.25$ & $3$ & $1.5$\\
$27$--$28$ & $2.5$--$4$ & $-18$ & $6$ & $2$\\
$27$--$28$ & $4$--$6$ & $-18.5$ & $3$ & $2$\\
$28$--$30$ & $2.5$--$4$ & $-18$ & $5$ & $2$\\
$28$--$29$ & $4$--$6$ & $-18.5$ & $2$ & $2.5$\\
$29$--$30$ & $4$--$6.5$ & $-18.75$ & $2$ & $3$\\
\bottomrule
\end{tabular}
\caption{Boxes of the direct certificate of Theorem~\ref{thm:chiral} (degrees): window parameter $k$ and the range
$-M\le t\le P$ inside which the bound $F(t)$ is used (on $[0,P]$ always, on $[-M,0]$ when $q>q_*$). The second and fourth rows are split at the midpoint in $a$.}
\label{tab:direct}
\end{table} The vectors $u,v$ of the theorem satisfy $u\cdot\e(0)=r$, $(u+v)\cdot\e(f)=1$, $v\cdot\e(f+a)=r$ and
$v\cdot\e(180^\circ-a)=1$. Masses $m,n,p,k'$ at the four contacts with $m\e(0)+n\e(f)=u/|u|$ and
$n\e(f)+p\e(f+a)+k'\e(180^\circ-a)=v/|v|$ are positive, with every other prefix and suffix shorter than one, so the
length is at least $|u|+|v|=F(t)$. At $t=0$, $x=y=\tan L$ and $F(0)=2\sec l$. With
$x'=x\cot g-1$ and $y'=1-y\cot f+x'\sin a/\sin f$, one finds
\[
 x'(0)+y'(0)=\frac{\sin60^\circ\sin L-\sin a\sin l}{\cos L\sin g\sin f},
\]
whose numerator is nonnegative exactly when $q\le q_*$. $F$ is strictly convex on the range used and $F'(1.5^\circ)>0$.
The bound $F(t)$ is used on $0\le t\le P$, and on $-M\le t\le0$ when $q>q_*$; outside $[-M,P]$, and in a fallback,
the four contacts alone give a bound above $2\sec l$, certified by interpolation. For $q>q_*$ convexity and $F'(0)<0$ give $F(t)>F(0)$
for $t<0$, so the unconstrained minimum lies at positive $t$.

\emph{Direct, the left side.} Let $q\le q_*$ and $-M\le t\le0$. Besides the four contacts use one more
disjunction: $w\ge1$ at $60^\circ-a$ or $w\ge r$ at $60^\circ$. Rotate all angles by $-60^\circ-L$, so that
\[
 E=-60^\circ-L,\quad A=-60^\circ+l,\quad B=-L,\quad C=l+t,\quad G=C+a,\quad H=60^\circ+l .
\]
Put $h=\sin L$, $v_0=\sin l$ and $R_0=v_0/h$. Choose the masses at $E$ and $H$ so that the prefix through $C$ sums to
$\e(-60^\circ)$ and the suffix containing $C,G,H$, and $B$ if it is the extra contact, sums to $\e(60^\circ)$. With
mass $p$ at the extra contact and $s,R_0s$ at $C,G$, taking determinants gives
\[
 jp+bs=h,\qquad \kappa p+ds=v_0,\qquad b=\sin(120^\circ-a+t),\quad d=\sin(60^\circ-t)+R_0\sin(60^\circ-a-t),
\]
with $(j,\kappa)=(\sin(60^\circ-a),0)$ for $A$ and $(\sin60^\circ,\sin(120^\circ-a))$ for $B$; in the original frame
these contacts are $E=0$, $A=60^\circ-a$, $B=60^\circ$ and $H=180^\circ-a$. The determinant and the
numerator of $s$ are positive; the numerator $hd-v_0b$ of $p$ decreases in $t$ and equals
$\sin60^\circ\sin L-\sin a\sin l\ge0$ at $t=0$, so $p\ge0$. Dot the two sums with their targets and add. The extra
mass has as coefficient exactly its normalised level $\cos l$ or $\cos L$, since $\e(-60^\circ)+\e(60^\circ)=\e(0)$, the
terms at $C,G$ give $s(\cos l+R_0\cos L)\cos t$, and the outer terms are their masses times their normalised levels;
so the weighted sum is at least $2$, strictly for $t\ne0$. The norm conditions are certified: the inner masses of
either sum total less than one, which makes the outer masses positive; deleting $C$ from the prefix or adding $G$ is
strict by $s<2\cos(60^\circ+C)$ and $R_0s<-2\cos(60^\circ+G)$; in the suffix $p<-2\cos(60^\circ-A)$ when $A$ is
adjoined and $p<2\cos(60^\circ-B)$ when $B$ is removed, unless $p=0$ (as at $q=q_*$, $t=0$), when the sum does not
change; shorter sums have mutual angles at most $90^\circ$, since
$B-E,H-C\le90^\circ$; and the full sum is $\e(0)$ minus the shared terms at $C$ and possibly $B$, whose total mass is
below one and whose projections on $\e(0)$ exceed $\tfrac12$ per unit mass. So the V is optimal for $q\le q_*$.

\emph{Direct, the cap.} If $q>q_*$ and $d=60^\circ-2a$ lies below the root (and below $P$), we must show that
$t>d$ gives more than $F(d)$. Take $u,v$ and their directions $U,V$ at $d$, and the actual contacts $E,C,G,H$ at $t$.
At $d$, $g=a$, so $V$ lies between $G(d)$ and $H$, with $H-V=\alpha$ and $V-G(d)=\beta$, where $|v|\cos\alpha=1$ and
$|v|\cos\beta=r$. Put $J=2V-H=V-\alpha$ and $K=J+a=V+\beta$; either $w(J)\ge1$ or $w(K)\ge r$. Give the available
direction $j$ the weight $b=0.13$ at $J$ or $0.38$ at $K$, and require
\[
 m\,\e(E)+n\,\e(C)=\e(U),\qquad n\,\e(C)+p\,\e(G)+k'\e(H)+b\,\e(j)=\e(V),
\]
with the order $E<C<J<G<K<H$. The masses are positive and the other prefix and suffix norms are below one
(certified). With $z=t-d$ and $Q=-(u+v)\cdot\e'(C(d))$, the shifted dot products are $\cos z-Q\sin z$ and
$r(\cos z+x(d)\sin z)$, and the projection at $J$ or $K$ equals its level; dotting with $u,v$ shows that the bound
exceeds $F(d)$ by $(n+rp)(1-\cos z)+(nQ-prx(d))\sin z$, and the coefficient of $\sin z$ is certified positive. The certificate covers $d<t\le P$; for $t>P$ the
interpolation bound above applies.

\emph{Attainment and chirality.} For $0\le t\le\min(1.5^\circ,60^\circ-2a)$ the links $u,v$ have the three relevant
differences $u$, $w=u+v$, $v$, with contacts $E,A$, then $B,C$, then $G,H$, of levels $r,1$ each. For the two not
imposed by construction, $u\cdot\e(A)$ and $w\cdot\e(B)$ increase strictly from their values at $t=0$ (derivative
checks), and the six contacts are ordered. For a difference of length at least $r$, let $\alpha,\beta$ be the radii
of its intervals of positive cosine at levels $1$ and $r$. For $u$ and $w$, $\alpha+\beta\ge60^\circ-a\ge a$ from the
separation of their two contacts; for $v$, $\alpha+\beta=g\ge a$, since its direction lies between its contacts. These
intervals are unambiguous on lifting around each pair, whose contacts are less than $90^\circ$ apart; repeat the pairs
every $180^\circ$ with signs switched. A bad direction between the end contact of one pair and the start contact of
the next shifts by $a$ at least to the next contact of level $r$, since $A$ to $B$, $C$ to $G$ and $H$ to $E+180^\circ$
are each $a$ apart, and no later than the end of the next interval of level $r$, since it precedes the start of the
next unit interval; inside a pair every direction is good at level one. So the path escapes directly. All inequalities above are strict off the stated $t$, so the velocities of any direct shortest path
are $u/|u|$ and $v/|v|$ with lengths $|u|,|v|$, each in one block. For $t>0$, $y$ increases and $x$ decreases from
their common value $\tan L$, so $|u|\ne|v|$. A mirror image of a direct shortest path that was itself direct-optimal
would make the path escape in both conventions at length below $2\sec l$, contradicting the reflected part.

The positivity, ordering and norm conditions in the direct and reflected arguments are certified in interval arithmetic
by bisection over boxes of $(a,q,t)$ and $(a,q,x,y)$; Section~\ref{sec:verify} describes the checks.

\section{Clipped corners}\label{sec:clip}

Fix an orientation and a path of length $\ell\le T$ that fits in the interior of $P$. Translate it so that
$\min X=\min Y=0$, and put $u=\max X<1$, $v=\max Y<r$, $M=\max(X-Y)$, $m=\min(X-Y)$. The translations keeping the path
in the interior of $P$ shift $X-Y$ by any amount in $(v-\frac{1+r}2,\frac{1+r}2-u)$, and the path lies in the interior
of $P\cap\{|X-Y|\le D\}$ if also the shift lies in $(-D-m,D-M)$. The two open intervals meet when
\begin{equation}\label{eq:cond}
 v+M<D+\tfrac{1+r}2,\qquad u-m<D+\tfrac{1+r}2,\qquad M-m<2D ,
\end{equation}
the fourth condition $u+v<1+r$ being automatic. The one-sided cut needs only the first.

\begin{lemma}\label{lem:three}
Let $0<a\le45^\circ$ and $0\le\lambda\le\frac12$. For a path of length $\ell$ with $X$-range $u$ and $Y$-range $v$, let $p$
maximise $X-Y$, $j$ maximise $Y$ and $k$ minimise $X$ on the path, and let $G=\max(X-Y)-\min X+\max Y$. Put
$N(\lambda)=\sqrt{(1-2\lambda)^2+4\lambda(1-\lambda)\sin^2(a/2)}$. Then
\[
 G\le\begin{cases}
 \ell\sin a+(1-\sin a)v & \text{if $k$ is visited between $p$ and $j$},\\
 \ell\sin a+(1-\sin a)u & \text{if $j$ is visited between $p$ and $k$},\\
 N(\lambda)\,\ell+\lambda(u+v) & \text{if $p$ is visited between $j$ and $k$}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
A linear functional $\phi=xX+yY$ has norm $|xn_1+yn_2|$; so $\|X\|=\|Y\|=1$, $\|X-\cos a\,Y\|=\|\cos a\,X-Y\|=\sin a$.
The path is at least as long as the two legs from the middle point, and $\phi(w)\le\|\phi\|\,|w|$ on each leg.

If $k$ is in the middle, put $A=p-k$ and $B=j-k$. Then $G=(X-Y)(A)+Y(B)$, which we write as
\[
 G=(X-\cos a\,Y)(A)+\sin a\,Y(B)+\bigl[(1-\sin a)(Y_j-Y_k)+(1-\cos a)(Y_k-Y_p)\bigr].
\]
The first two terms are at most $\sin a(|A|+|B|)$. If $Y_k\ge Y_p$ the bracket is at most $(1-\sin a)(Y_j-Y_p)$,
because $1-\cos a\le1-\sin a$; otherwise it is at most $(1-\sin a)(Y_j-Y_k)$. Either way it is at most $(1-\sin a)v$.

If $j$ is in the middle, put $A=p-j$ and $B=k-j$. Then $G=X(A)-X(B)-Y(A)$, and
\begin{align*}
 G-(1-\cos a)(X_p-X_k)-(\cos a-\sin a)(X_j-X_k)&=(\cos a\,X-Y)(A)-\sin a\,X(B)\\
 &\le\sin a\,(|A|+|B|).
\end{align*}
The two subtracted terms have nonnegative coefficients summing to $1-\sin a$, and each difference is at most $u$.

If $p$ is in the middle, then $G=(X-Y)(p)-X(k)+Y(j)$, and
\[
 G-\lambda(X_j-X_k)-\lambda(Y_j-Y_k)=\phi_1(j-p)+\phi_2(k-p),\qquad
 \phi_1=(1-\lambda)Y-\lambda X,\quad \phi_2=\lambda Y-(1-\lambda)X .
\]
Both functionals have norm $N(\lambda)$, since $|(1-\lambda)n_2-\lambda n_1|^2=(1-2\lambda)^2+4\lambda(1-\lambda)
\sin^2(a/2)$. The subtracted differences are at most $u$ and $v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clip}]
Here $v+M=G$. Since $u<1\le r$, $v<r$ and $\ell\le T$, Lemma~\ref{lem:three} with $\lambda=0.49$ gives
$G<T\sin a+(1-\sin a)r$ or $G<N(0.49)\,T+0.49(1+r)$. The first bound equals $A+\frac{1+r}2$. The second is below it on
all of $\mathcal R$, certified in interval arithmetic. So $D\ge A$ gives the first condition of~\eqref{eq:cond}.
Exchanging the roles of $X$ and $Y$ exchanges $u$ and $v$ in the three bounds and gives the second. For the third,
$M-m\le\|X-Y\|\,\ell=2\ell\sin\frac a2$; it holds for $\ell<T$ when $D\ge T\sin\frac a2$, and for $\ell=T$ when
$D>T\sin\frac a2$.

So every path shorter than $T$ that fits in the interior of $P$ at some orientation fits in the interior of $F$ at the
same orientation. Every path shorter than $T$ fits in $P$ by Theorem~\ref{thm:V}, hence in $F$, so $E(F)\ge T$;
$F\subseteq P$ gives $E(F)\le T$. A path of length $T$ that escapes $F$ cannot fit in $P$ (in the two-sided case when
$D>T\sin\frac a2$), so it is a V. The argument works one orientation at a time, so it covers both conventions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:universal}]
$D_2<0.55$ is certified in interval arithmetic over $\mathcal R$. Each forest $F$ of the corollary contains the points
$(X,Y)=(\tfrac12,\tfrac12-D)$ and $(-\tfrac12,D-\tfrac12)$ with $D=0.55$. Their distance is
$\sqrt{1+e^2-2e\cos a}/\sin a$ with $e=1-2D$, which decreases in $e$ for $e<\cos a$, so it is at least its value at
$D=D_2$, and that value exceeds $T$ by more than $0.054$ on $\mathcal R$ (interval arithmetic). A fat forest has
escape length equal to its diameter, while $E(F)=T$ is smaller than the diameter.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Take the path through $p$, then $k$, then $j$, with $k=(0,0)$, $p=((\ell-v)\sin a,0)$ reached along $Y=0$, and
$j=(v\cos a,v)$ reached along $n_2$, in $(X,Y)$ coordinates. Its legs have lengths $\ell-v$ and $v$, its $X$-range is
$\max\{(\ell-v)\sin a,v\cos a\}$ and $G=(\ell-v)\sin a+v$. On $\mathcal R$, $r\cos a<1$ and $(T-r)\sin a<1$, so with
$\ell=T-\varepsilon$ and $v=r-\varepsilon$ the path fits in the interior of $P$ for small $\varepsilon>0$, while
$G-\frac{1+r}2=A-O(\varepsilon)$; the first condition of~\eqref{eq:cond} fails for every $D<A$. For the two-sided cut, a
segment of length $\ell<T$ parallel to $n_1-n_2$ has $X$- and $Y$-ranges $\ell\sin\frac a2<1$ and
$M-m=2\ell\sin\frac a2$, so the third condition fails for $D<T\sin\frac a2$ as $\ell\to T$.
\end{proof}

\section{Verification}\label{sec:verify}

\emph{Hand checks.} Lemmas~\ref{lem:exist}--\ref{lem:roots}, the proof of Theorem~\ref{thm:finite} (every inequality,
including the constants), the deletion, separation and cut steps of Theorem~\ref{thm:optimizers}, the direct case of
Theorem~\ref{thm:large}, all of Theorem~\ref{thm:noV}, the reductions and identities of Theorems~\ref{thm:V}
and~\ref{thm:chiral}, and Lemma~\ref{lem:three} were checked by hand by a second reader. The final combination of
cases in Theorem~\ref{thm:optimizers} was read but not rederived line by line.

\emph{Certificates.} All certificates use interval arithmetic (Arb, through python-flint); SciPy only proposes masses.
For Theorem~\ref{thm:V}, the analytic and interpolation certificates over $\mathcal R$ in all fallback patterns use
budget~\eqref{eq:budget}, in sixteen units; a second certificate, written independently from the proof text with the
conservative budget that adds $\frac12UW^2$, covers the same set with $27{,}582$ analytic and $45{,}427$ interpolation
boxes. For Theorem~\ref{thm:chiral}, the direct conditions are certified by bisection over $(a,q,t)$, and the reflected
lower bound twice: by the original certificate and by an independent one (constant masses per box with an
interpolation budget, and a mean-value form of the analytic test; $80$ units, all certified). For
Theorem~\ref{thm:large}, the reflected four-contact and triple-norm tests, twice: by the original certificate and by
an independent one written from the text above ($86$ leaves for the triple-norm test and $358$ for the four-contact
test). For Theorem~\ref{thm:clip}, the bound of
Lemma~\ref{lem:three} with $\lambda=0.49$ below $A$ over $\mathcal R$ ($130$ boxes), $D_2<0.55$, $r\cos a<1$,
$(T-r)\sin a<1$, and the distance bound of Corollary~\ref{cor:universal}. The direct conditions of
Theorem~\ref{thm:chiral} have only the original certificate, read and rerun but not rewritten independently. All $131$
computations of the original certificates were rerun one at a time from a clean copy; every one exited normally, and
every output equals the original as a multiset of lines once timings and the echoed command are removed.

\emph{Mutation tests.} A certificate is tested by planting a wrong version and checking that it then fails. With the
untouched control passing every time, all of the following were rejected: $16$ mutants of the independent
certificate and claims of Theorem~\ref{thm:V} and of the checks behind Theorem~\ref{thm:clip},
Corollary~\ref{cor:universal} and Proposition~\ref{prop:sharp}; $2$ of the $\lambda$ bound ($\lambda=\tfrac12$ and
$0.4$, both false somewhere on $\mathcal R$) and $2$ of the side checks of Corollary~\ref{cor:universal} (the distance margin and the gap between the two terms
of $D_2$); $3$ of the original direct certificate of
Theorem~\ref{thm:chiral} and $2$ of the original reflected certificate of Theorem~\ref{thm:large}; $2$ of the
independent reflected certificate of Theorem~\ref{thm:chiral}, claiming values $0.1\%$ and $0.001\%$ above the V,
which are false because the V attains its value, and which fail near $(x,y)\approx(-0.07,0.02)$ and $(-0.01,-0.01)$ at box width
$1/256$; and $2$ of the independent certificate of Theorem~\ref{thm:large}, with margins $3\%$ and $10\%$ stronger
than its proof uses (its measured slack is $2.2\%$ and $7.7\%$). Mutants that demand a margin rather than a false value
show only that the check can fail. Codex's original certificates of Theorem~\ref{thm:V} and of the reflected part of
Theorem~\ref{thm:chiral} were not mutated; both have independent certificates that were.

\emph{Numerical cross-checks} (not proofs). A multistart optimiser over polygonal paths of two to four links, whose
escape slack is sampled on $20{,}000$ directions with refinement at sampled crossings of the two tests and at sampled
minima, never beat the stated values. At six points of $\mathcal S$ it met the reflected value to $2\times10^{-14}$ and
stayed $1.27\times10^{-6}$ to $9.75\times10^{-5}$ above the direct formula ($1.6\times10^{-14}$ at $a=30^\circ$, where the
two coincide). At eight points with $a\ge60^\circ$ it came within $4.1\times10^{-7}$ of Theorem~\ref{thm:large} at seven
of them, and stayed $0.020$ above at $a=75^\circ$, $r=2$, where the answer is the strip path, whose arcs a polygonal
search cannot reproduce. Deng's values agree as stated in Section~\ref{sec:results}. The
three-link path of Section~\ref{sec:noV} escapes with reflections at $400$ random parameters, and the criterion
$l+L\ge a$ matches a direct escape test at $600$. Lemma~\ref{lem:three} was tested on $60{,}000$ paths.

\section{What remains open}

Theorem~\ref{thm:finite} does not give a closed form. Explicit answers are still missing for most parallelograms with
$30^\circ<a<60^\circ$, for small angles, and outside the regions $\mathcal R$ and $\mathcal S$ near the V, whose
boundaries the certificates do not optimise. Cuts deeper than $D_2$ may leave the escape length unchanged; showing that
needs an argument using more than one orientation at a time. Codex's second round claims such an argument, with a
certificate, down to the two-sided depth $D=A-\sin(a)/125$ on $\mathcal R$, and for one cut down to
$\min\{T\sin(a/2),\,A-\sin(a)/125\}$; these await an independent check and are not used here. Below those depths the
question is open.

\section*{Reproduction}

The proof texts, the certificates, the independent rechecks and the mutation suites are in the folder
\path{bellman-forest-parallelograms} of \url{https://github.com/jvvk/mathematics} (Python~3 with python-flint, NumPy,
SciPy and mpmath).

\section*{Acknowledgement and use of AI}\label{sec:ai}

The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra), in two rounds of open-ended work, found
Theorems~\ref{thm:finite}--\ref{thm:chiral} and their proofs: the sorted-path reduction and realisation test, the root
rule, the switch argument, the classification of shortest paths, the closed form above $60^\circ$, the exclusion of the
V above $30^\circ$, the V band with its six-contact lower bound and certificates, and the transition and chirality with
their certificates. It also found the fixed-orientation transfer behind Theorem~\ref{thm:clip} and, as referee of an
earlier draft, proposed the parameter $\lambda$ in Lemma~\ref{lem:three}; as referee of a draft of this version it
found the precedents of Schaer, Jones and Schaer, Gerriets and Poole, Gibbs and Koshevoy and Mosler, the remark of
Canel on convex forests, and gaps in the proofs of Theorems~\ref{thm:finite}--\ref{thm:noV} and~\ref{thm:chiral}
that are now closed. Anthropic's Claude (Opus 5.5) checked the
proofs by hand, reran every certificate, wrote the independent certificates, the numerical cross-checks and the mutation tests, proved
Lemma~\ref{lem:three} and Proposition~\ref{prop:sharp}, certified the $\lambda$ bound, and drafted the text. The author
is responsible for the content.

\end{document}